\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{proposition}{Proposition}

\title{Deterministic Hierarchical Multi-Krum Composition Is False:\\
A Machine-Checked Counterexample and a Probabilistic Repair\\
\large The Credited-Weight Guard Does Not Compose}
\author{Ryan Williams\\
Sovereign Mohawk Proto LLC, Seattle, Washington, USA\\
ORCID: 0009-0005-1126-7004\\
Email: \texttt{r.williamspbg@gmail.com}\\
GitHub: \texttt{rwilliamspbg-ops}}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Hierarchical federated-learning systems often aggregate first within committees
and then across committee outputs. A tempting deterministic claim is that a
recursive honest-majority guard at the root implies an honest majority among
all leaves. We show that this claim is false for a natural credited-weight
guard: a child committee that passes its local check is credited by its parent
with its full leaf weight, while a failing child is credited with zero. In a
five-leaf Lean~4 counterexample, one child contains two honest leaves and one
Byzantine leaf, the other contains two Byzantine leaves, the root guard
passes, and yet three of five leaves --- $60\%$ --- are Byzantine. The failure
is structural: binary gate outcomes discard each child's internal Byzantine
count. We then separate two repairs. First, a predicate stated directly about
actual Byzantine counts does compose deterministically, although a runtime
generally cannot observe those counts. Second, under an explicit model in
which each node is independently Byzantine with probability $p$, we formalize
an exact rational Chernoff bound for committee guard failure. For $200$
committees of $50{,}000$ nodes at $p=1/10$, the probability that any committee
reaches the runtime Multi-Krum precondition threshold is at most
$400/10^{1000}$ in the model. This is not a deployment guarantee: committee
assignment, adaptive corruption, Sybil resistance, and selection safety require
additional assumptions and are not established by the bound.
\end{abstract}


\medskip
\noindent\textbf{Disclosure of related versions.} A longer related preprint by
the author appeared on Research Square on 12 November 2026 (DOI:
10.21203/rs.3.rs-11694611/v1) \cite{williams-rs}, and a related Multi-Krum note
was deposited on Zenodo on 21 December 2026 (DOI: 10.5281/zenodo.25502251)
\cite{williams-zenodo}. This note is a focused, claim-narrowed revision that
follows the repository at commit
\texttt{f82edc86a26ccbbb77a1bfb029ad7ea514854934} where earlier wording was
broader. Lean sources are included in the \texttt{anc/} directory of the
submission archive and are also available in the public repository
\cite{smp-repo}.

\section{Introduction}

Federated learning trains models across decentralized data holders
\cite{mcmahan}. Byzantine-robust aggregators such as Krum and Multi-Krum were
developed to limit the influence of malicious or faulty participants in
comparatively flat topologies \cite{blanchard,yin}. Hierarchical variants
introduce intermediate aggregators or committees for communication and
organizational reasons \cite{liu,abad}. This raises a composition question
that can be stated without any machine-learning background:

\begin{quote}
If a hierarchical aggregation tree passes a recursive local honest-majority
guard, does it follow that fewer than half of all leaves are Byzantine
(faulty or adversarial)?
\end{quote}

The answer depends on what the parent knows about a child. If the parent
receives only a binary verdict --- this committee passed or failed --- and
credits a passing committee with all of its leaf weight, the answer is no. The
internal composition of the passing committee is erased. A committee that is
nearly half Byzantine contributes as much credited weight as a wholly honest
committee, while Byzantine leaves in a failing committee disappear from the
credited accounting.

This note makes that point precise in three steps:
\begin{enumerate}
\item \textbf{Counterexample.} A concrete five-leaf tree in Lean~4 satisfies
the recursive credited-weight predicate at the root while $60\%$ of its leaves
are Byzantine.
\item \textbf{Corrected deterministic accounting.} If every child has an honest
majority by actual count, then the parent does too. This is elementary, but it
identifies exactly what information the credited-weight rule discards.
\item \textbf{Probabilistic repair.} Under i.i.d.\ Bernoulli Byzantine
labeling, an exact rational Chernoff argument bounds the probability that any
committee reaches a specified Byzantine-count threshold. A companion result
covers sampling without replacement (the hypergeometric model) under its own
stated assumptions.
\end{enumerate}

The contribution is deliberately narrow. We do not prove that Multi-Krum
selection is unconditionally safe, that a deployed committee-election mechanism
realizes i.i.d.\ sampling, or that the Go runtime is formally refined by the
Lean model. Those limitations are part of the result's claim boundary
(Section~\ref{sec:limits}).

\section{Model}

\subsection{Aggregation trees and credited weight}

The Lean development represents a hierarchy by an inductive tree:
\begin{verbatim}
inductive HTree where
  | leaf (byzantine : Bool)
  | node (children : List HTree)
\end{verbatim}
For a tree $t$, let $N(t)$ be its total number of leaves and $B(t)$ its actual
number of Byzantine leaves. The credited safe weight $W(t)$ is defined
recursively. An honest leaf has weight $1$ and a Byzantine leaf weight $0$. For
an internal node, each child $c$ contributes
\[
\begin{cases}
N(c), & \text{if } 2W(c) > N(c),\\
0, & \text{otherwise.}
\end{cases}
\]
Thus a passing child is credited with its \emph{full} leaf count, not merely
its honest-leaf count. The recursive guard is
\[
\operatorname{safe}(t) \iff 2W(t) > N(t).
\]
The deterministic composition claim under examination is
\begin{equation}
\operatorname{safe}(t) \implies 2B(t) < N(t)
\label{eq:claim}
\end{equation}
for every tree $t$. The right-hand side says that Byzantine leaves are a
strict minority by actual count.

This model abstracts away gradients, distances, model quality, network timing,
and the details of Multi-Krum selection. It isolates the accounting rule by
which local guard outcomes are combined. That abstraction is both the strength
and the limit of the counterexample: it refutes implication
\eqref{eq:claim} for this credited-weight rule, not every conceivable
hierarchical aggregation protocol.

\subsection{Probabilistic committee model}

For the repair, consider $T$ committees, each of size $c$. Each node is
independently Byzantine with rational probability $p$, where $0 \le p \le 1$.
The Byzantine count in one committee is therefore modeled as
$\operatorname{Binomial}(c,p)$. For a threshold $k$, write
\[
\operatorname{binomialTail}(c,k,p)=\Pr[X\ge k],
\qquad X\sim\operatorname{Binomial}(c,p),
\]
as an exact rational expression in Lean. The model does not describe
adversarial placement after committees are known, correlated compromise, or
Sybil creation. Sampling without replacement from a finite population is a
different model, treated separately in Section~\ref{sec:hyper}.

\section{The counterexample}

Define two child committees:
\[
A = [\text{honest},\text{honest},\text{Byzantine}],
\qquad
B = [\text{Byzantine},\text{Byzantine}],
\]
and let the root have children $A$ and $B$. The counts are:

\begin{center}
\begin{tabular}{lrrrrl}
\toprule
Subtree & Leaves $N$ & Byzantine $B$ & Credited weight $W$ & Safe? & Check\\
\midrule
$A$ & 3 & 1 & 2 & Yes & $2\cdot2>3$\\
$B$ & 2 & 2 & 0 & No & $2\cdot0\not>2$\\
Root & 5 & 3 & 3 & Yes & $2\cdot3>5$\\
\bottomrule
\end{tabular}
\end{center}

At the root, $A$ passes and therefore contributes all three of its leaves to
credited weight. $B$ fails and contributes zero. Hence
$W(\mathrm{Root})=3$, so the root is safe under the recursive predicate. But
$B(\mathrm{Root})=3$ and $N(\mathrm{Root})=5$; consequently,
\[
\neg\bigl(2B(\mathrm{Root}) < N(\mathrm{Root})\bigr),
\]
because $2\cdot3=6\not<5$. Three of five leaves, or $60\%$, are Byzantine.

In Lean, the witnesses are \texttt{hierarchical\_counterexample\_A},
\texttt{hierarchical\_counterexample\_B}, and
\texttt{hierarchical\_counterexample\_Root}. The principal theorem is
\texttt{hierarchical\_composition\_counterexample}, which states exactly
\begin{verbatim}
hierarchical_counterexample_Root.safe /\
~ (2 * hierarchical_counterexample_Root.byzantineLeaves
    < hierarchical_counterexample_Root.totalLeaves)
\end{verbatim}
in \texttt{proofs/LeanFormalization/Theorem1BFT.lean}, proved by kernel-checked
\texttt{decide}. Companion lemmas record that $A$ is safe, $B$ is not safe, and
the root is safe.

Two precision points matter. First, it would be inaccurate to describe this
witness by saying that \emph{every} child passes: $B$ does not. The disproved
statement is that root safety under credited-weight accounting implies a global
honest majority. Second, the theorem is about the stated accounting predicate.
It does not, by itself, exhibit gradient vectors that defeat a particular
Multi-Krum selection rule.

\subsection{Why the mechanism fails}

The credited-weight rule makes two information-destroying moves:
\begin{itemize}
\item \textbf{Laundering inside a passing child.} $A$'s Byzantine leaf is
included in the three units of weight credited to $A$ at the root.
\item \textbf{Erasure inside a failing child.} $B$'s two Byzantine leaves
contribute no credited weight, but they also do not count against the root's
credited majority except through the denominator $N=5$.
\end{itemize}
Changing a numerical threshold does not restore the discarded internal counts.
As an elementary pen-and-paper extension --- not an additional Lean theorem in
the cited module --- take $A$ to have $m+1$ honest and $m$ Byzantine leaves and
$B$ to have $2m$ Byzantine leaves. Then $A$ passes, the root receives credited
weight $2m+1$ out of $4m+1$ leaves and passes, while the Byzantine fraction is
$3m/(4m+1)$, approaching $3/4$ as $m$ grows. The five-leaf case is $m=1$. This
family illustrates that $60\%$ is not a special boundary for the accounting
rule, although only the concrete five-leaf statement is the machine-checked
counterexample cited here. Any-threshold or any-depth generalizations of this
observation are prose, not Lean theorems.

\section{A deterministic predicate that does compose}

Define actual-count safety by
\[
\operatorname{fractionSafe}(t) \iff 2B(t) < N(t).
\]
Unlike credited-weight safety, this predicate composes over children.

\begin{proposition}[Actual-count composition]
If a node has at least one child and every child is
\texttt{fractionSafe}, then the node is \texttt{fractionSafe}.
\end{proposition}

\begin{proof}
For each child $c$, $2B(c)<N(c)$. Summing these strict inequalities over the
nonempty child list gives $2\sum_c B(c)<\sum_c N(c)$, which is the desired
statement.
\end{proof}

The Lean theorem is \texttt{HTree.fractionSafe\_node\_of\_forall} in
\texttt{proofs/LeanFormalization/ProtocolSafety.lean}. The same module proves
\texttt{hierarchical\_counterexample\_safeButFractionUnsafe}: the
counterexample root is credited-weight safe, but neither the root nor child
$B$ is actual-count safe.

This proposition should not be mistaken for a runtime algorithm. A Byzantine
participant does not ordinarily label itself, so the runtime cannot directly
compute $B(t)$. The proposition instead identifies the missing information:
composition is valid for actual counts, not for binary pass/fail credit.

\section{Probabilistic repair}

\subsection{Why a first-moment bound is not enough}

The development first formalizes elementary bounds
(\texttt{binomial\_mean}, \texttt{binomialTail\_le\_one},
\texttt{binomial\_markov}, \texttt{probabilistic\_hierarchical\_bound}). At the
concrete parameters below, the Markov bound evaluates to $40$ --- larger than
$1$ and therefore useless
(\texttt{probabilistic\_bound\_too\_loose\_at\_deployment\_scale}). We record
this negative calibration explicitly: it is the reason an exponential bound is
needed, and it prevents the weaker statement from being quoted as evidence.

\subsection{Exact rational Chernoff bound}

For rational $z\ge1$, define
\[
\operatorname{chernoffBoundZ}(c,k,p,z)
  = \frac{(1-p+pz)^c}{z^k}.
\]
The Lean theorem \texttt{binomialTail\_le\_chernoffBoundZ} proves, for
$0\le p\le1$ and $z\ge1$,
\begin{equation}
\Pr[X\ge k] \le \operatorname{chernoffBoundZ}(c,k,p,z),
\qquad X\sim\operatorname{Binomial}(c,p).
\label{eq:chernoff}
\end{equation}
This is the exponential-moment method underlying Chernoff bounds
\cite{chernoff,hoeffding}, formalized over $\mathbb{Q}$ with rational base $z$
rather than through a transcendental moment-generating function. For $T$
committees, the development proves the union-style statement
\begin{equation}
1-\bigl(1-\operatorname{binomialTail}(c,k,p)\bigr)^T
  \le T\cdot\operatorname{chernoffBoundZ}(c,k,p,z)
\label{eq:union}
\end{equation}
as \texttt{chernoff\_hierarchical\_bound} (reusing
\texttt{theorem4\_union\_bound} from
\texttt{Theorem4ChernoffBounds.lean}). The left side is the model probability
that at least one committee reaches threshold $k$, under the stated
independence assumptions.

\subsection{Attachment to the runtime precondition}

The Go Multi-Krum path refuses to run unless $n>2f+2$, where $n$ is the
committee size and $f$ is the configured Byzantine allowance. For a committee
of size $c$, define
\[
\operatorname{guardThreshold}(c)=\left\lfloor\frac{c-1}{2}\right\rfloor
\]
using natural-number division. The theorem \texttt{guardThreshold\_correct}
proves
\[
c\le 2f+2 \iff \operatorname{guardThreshold}(c)\le f.
\]
Thus the threshold is exactly the realized Byzantine count at which the
runtime precondition fails. Specializing \eqref{eq:union} gives
\texttt{multikrum\_guard\_failure\_prob}, a bound on the model probability that
any of $T$ committees violates that precondition.

\subsection{Concrete instance}

Take $T=200$, $c=50{,}000$, $p=1/10$, and $z=2$. There are two nearby
thresholds that must not be conflated:
\begin{itemize}
\item At the majority-breaking threshold $k=25{,}000$,
\texttt{chernoff\_hierarchical\_bound\_deployment\_scale} proves a bound of
$200/10^{1000}$ (via \texttt{chernoffBoundZ\_deployment\_scale\_tiny}, a bound
of $1/10^{1000}$ for one committee).
\item At the runtime-precondition threshold
$k=\operatorname{guardThreshold}(50{,}000)=24{,}999$,
\texttt{multikrum\_guard\_failure\_deployment\_scale} proves a bound of
$400/10^{1000}$.
\end{itemize}
The second number is the relevant one for the statement ``some committee
refuses to run because $n>2f+2$ cannot hold.'' The first is a statement about
reaching $25{,}000$ Byzantine nodes in a committee. Neither number is a
measured failure rate. The parameters multiply to $10{,}000{,}000$ modeled
nodes, but that product is a theorem parameter, not evidence that a
10-million-node deployment was run.

The large exponent is handled without \texttt{native\_decide} in these
theorems. For $k=25{,}000$,
\[
\operatorname{chernoffBoundZ}(50000,25000,1/10,2)
=\frac{(11/10)^{50000}}{2^{25000}},
\]
and the comparison with $10^{-1000}$ is reduced through common 1000th powers to
an exact integer inequality decided by \texttt{norm\_num}. There is no
\texttt{sorry}, \texttt{admit}, declared axiom, or \texttt{native\_decide} in
\texttt{Theorem1BFT.lean} or \texttt{ProtocolSafety.lean} (the word
\texttt{native\_decide} occurs only in comments explaining its removal);
\texttt{decide} and \texttt{norm\_num} steps are kernel-checked. This
statement is scoped to the cited modules; it is not a claim that every
declaration elsewhere in the repository avoids \texttt{native\_decide}.

\section{Sampling without replacement: the hypergeometric correction}
\label{sec:hyper}

Independent Bernoulli labeling is an idealization. A committee drawn uniformly
without replacement from a finite population of $N$ nodes containing a fixed
set of $K$ Byzantine nodes has a hypergeometric Byzantine count. The
development now formalizes this model as well
(\texttt{HypergeometricCommittee.lean}): for rational $z\ge1$, $K\le N$,
$c\le N$, and $N>0$,
\[
\sum_i z^i \Pr[X=i] \;\le\; \Bigl(1-\tfrac{K}{N}+\tfrac{K}{N}z\Bigr)^c
\qquad\text{(\texttt{hypergeometricMGF\_le})},
\]
and consequently
\[
\Pr[X\ge k] \;\le\;
\frac{\bigl(1-\frac{K}{N}+\frac{K}{N}z\bigr)^c}{z^k}
\qquad\text{(\texttt{hypergeometricTail\_le\_chernoff})},
\]
the same Chernoff form as \eqref{eq:chernoff} with $p=K/N$. A union bound over
committees under biased selection is proved in \texttt{CommitteeSelection.lean}
(\texttt{hypergeometric\_biased\_union\_bound}).

The scope of this correction is narrow and must not be overstated:
\begin{itemize}
\item The Byzantine set is fixed \emph{before} the draw. An adversary who
chooses whom to corrupt after seeing the committee defeats the bound with
probability one; this is itself formalized
(\texttt{posthoc\_adversary\_failure\_probability\_one}).
\item The formalization is about the count distribution. It does not formalize
a bijection between cardinality-based and count-based probability mass
functions, nor that a VRF lowest-scores election realizes a uniform subset.
Committee assignment in a deployed system therefore remains an assumption, in
the same spirit as the Bernoulli idealization of sortition-style election
\cite{algorand}.
\item The concrete instantiation in the source is hypothetical and small
($N=1000$, $c=5$), where a 200-way union bound is vacuous. The Bernoulli
parameters $c=50{,}000$ must not be reused as a hypergeometric population;
doing so is degenerate. No deployment-scale hypergeometric number is claimed.
\end{itemize}
Accordingly, the headline bound of this note remains the Bernoulli-model
statement of Section~5; the hypergeometric results show the same proof
technique survives without-replacement sampling under a fixed-adversary-set
assumption, and they delimit exactly where that assumption breaks.

\section{Selection safety: what the guard bound does not settle}

Bounding how many Byzantine nodes land in a committee is not the same as
proving that the aggregator selects a good update. The repository contains
model-conditional selection results (for example \texttt{krum\_selection\_safe}
in the Krum selection modules) that assume clustering, separation, and margin
conditions on honest and Byzantine vectors, together with single-minimizer
infiltration analyses and witnesses that separation assumptions are necessary.
Those results are conditional on geometric hypotheses that a deployment must
establish separately; they do not bound the number of Byzantine winners in
general, and nothing in this note should be read as claiming unconditional
Multi-Krum selection safety. The guard-precondition bound and selection safety
are separate obligations, and conflating them would repeat, in a new form, the
accounting error refuted in Section~3.

\section{Discussion}

The negative and positive results answer different questions. The
counterexample shows that a parent cannot infer a global honest majority from
credited-weight guard success. If a protocol's safety argument silently
replaces a child's actual Byzantine count by either zero or the child's full
size, the argument is unsound. This can happen even when each local rule looks
reasonable in isolation.

The actual-count proposition shows what would compose if ground-truth counts
were available. In practice, a protocol must instead obtain safety from some
combination of identity binding, unpredictable assignment, cryptographic
attestation, robust selection, auditing, or explicit probabilistic modeling.
The Chernoff repair addresses only unpredictable composition under the stated
models. It bounds how often committees contain too many Byzantine nodes; it
does not prove that the selected gradients are good, that honest gradients
cluster, that Byzantine gradients are separated, or that an election mechanism
samples committees as modeled.

This distinction also clarifies the role of fail-closed behavior. If a
committee cannot satisfy $n>2f+2$ for its configured $f$, refusing to aggregate
is safer than silently weakening $f$ or crediting the committee as honest. But
fail-closed behavior is a runtime policy, not a proof that the realized
Byzantine count is below $f$. The probabilistic theorems quantify precondition
failure only after a sampling model is assumed.

\section{Claim boundary and limitations}
\label{sec:limits}

\begin{enumerate}
\item \textbf{Accounting model, not full protocol semantics.} The
counterexample does not model gradient geometry, Multi-Krum scores,
convergence, or adaptive attacks on model updates. Deterministic composition
is false only for the credited-weight/binary-gate guard as formalized.
\item \textbf{Not every local rule is refuted.} A rule that propagates actual
counts, sufficiently detailed histograms, or other compositional certificates
is outside the counterexample; actual-count composition is true but generally
unobservable at runtime.
\item \textbf{Sampling models are idealized.} The Bernoulli bound assumes
independent Byzantine status with common probability $p$. The hypergeometric
bound assumes a fixed Byzantine set drawn against uniformly without
replacement. Neither covers adaptive corruption after assignment (formally
probability-one failure in the posthoc model), correlated compromise, or
biased assignment beyond the stated biased-union variant.
\item \textbf{Assignment is not instantiated in Lean.} No theorem here proves
that a deployed VRF-sortition election realizes Bernoulli labeling or a uniform
subset. That correspondence is empirical.
\item \textbf{Selection safety is separate} (Section~7) and conditional on
clustering/separation/margin assumptions not established here.
\item \textbf{Identity and Sybil resistance are separate.} If one adversary can
create many identities, a per-node probability $p$ may not describe the system.
\item \textbf{Go--Lean correspondence is empirical.} The Lean theorems are
about stated models. Tests, pinned vectors, and trace replay can check
correspondence on exercised cases, but Lean does not invoke or verify the Go
binary as a whole.
\item \textbf{Scale is parameterized.} $200\times50{,}000$ is an arithmetic
instance of the bound, not a claim of a 10-million-node deployment, measured
operational reliability, or a deployment guarantee.
\item \textbf{Standing assumptions.} The repository carries four standing
assumptions elsewhere in the development, recorded in
\texttt{docs/CLAIM\_BOUNDARY\_V1.md} (included in \texttt{anc/}); none is
consumed by the theorems cited here on their face. Compilation evidence is the
repository CI (formal-proof verification workflows) at the cited commit; this
note does not claim independent re-compilation by a third party.
\end{enumerate}

\section{Methodology and AI provenance}

Theorem statements were checked against the Lean~4 sources at commit
\texttt{f82edc86a26ccbbb77a1bfb029ad7ea514854934} of the public repository
\cite{smp-repo}, using toolchain \texttt{leanprover/lean4:v4.30.0-rc2} and
Mathlib \cite{lean4,mathlib}. The \texttt{anc/} directory contains
\texttt{Theorem1BFT.lean}, \texttt{ProtocolSafety.lean},
\texttt{Theorem4ChernoffBounds.lean}, \texttt{Common.lean},
\texttt{HypergeometricCommittee.lean}, \texttt{CommitteeSelection.lean},
\texttt{lean-toolchain}, \texttt{lakefile.lean} (the repository's Lake file is
a \texttt{.lean} file, included as-is), \texttt{lake-manifest.json}, and
\texttt{CLAIM\_BOUNDARY\_V1.md}. Ancillary files are published unchecked by the
archive; a full repository checkout is needed to build, since the modules
import further repository and Mathlib dependencies.

This work was developed by the author with AI assistance (Muse) for
formalization review, claim checking, and manuscript preparation. Theorem
statements were checked against the Lean sources at the cited commit. The
author understands the statements, proofs, and limitations claimed, takes
responsibility for the submission, and makes all submission attestations
personally.

\section{Conclusion}

Credited-weight honest-majority guards do not compose deterministically: a
five-leaf tree passes at the root while $60\%$ of its leaves are Byzantine. The
reason is not a poor threshold choice but loss of internal count information at
committee boundaries. Actual-count safety composes, but ground-truth counts are
not normally observable. Under explicit i.i.d.\ Bernoulli --- and, with a fixed
adversary set, hypergeometric --- sampling models, exact rational Chernoff
bounds make committee guard failure exponentially unlikely at the stated
parameters. Keeping those statements separate --- the counterexample, the
counting proposition, and the model-bound probabilities --- is essential to an
honest hierarchical Byzantine-resilience claim.

\end{document}